\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Integral points over finite extensions of an abelian cubic tower},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Integral points over finite extensions\\of an abelian cubic tower}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a computable totally real abelian extension
of the rationals in which a single equation encodes program
outputs over every finite extension.
The same equation works simultaneously in all intermediate
rings between the integers and a prescribed finite localisation.
We separate the outputs by ramification in cyclic cubics and
use unit equations on a curve of genus four to reject unwanted
points.
A quadratic form controls both real size and the allowed
denominators over totally real fields.
Existence remains undecidable with finitely many solutions
promised, in degree five for two variables and in degree
eight for three or four variables in the totally real case.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

The number of unknowns depends on where the witnesses may
lie. Sun and Xie~\cite[Theorem~1.1]{SX} give representations
with five ordinary integers, or with three integers and
one nonnegative integer. Shlapentokh~\cite{Sh103} studied
Diophantine definitions in extensions of totally real fields.
Ganz~\cite[Theorem~5.2(3)]{Ganz103} constructs a computable
algebraic field with decidable root set and a complete
problem for systems of quadratics in three variables.
Here we study the actual set of solutions to one equation
in a ring of algebraic integers. We do not resolve the
three- or four-variable problem over \(\Z\).

\begin{definition}
Fix a computable enumeration of programs and write \(W_j(e)\)
for the set of distinct nonnegative integers printed by program
\(j\) on input \(e\). Repetitions are ignored and
\(\mathbb N\) includes zero. Work in a fixed computable
algebraic closure of \(\Q\). A field has \emph{effective
Northcott} if one can list all its elements up to any given
rational bound on absolute multiplicative Weil height \(H\).
\end{definition}

In a tower of nonnormal cubics a count of individual point
fields is possible~\cite[Section 618]{Comp118}. A Galois
tower has many diagonal cubic subfields. We count independent
factors in a compositum instead. Shanks' cyclic cubics supply
these factors. We choose their ramification so that a new
point for one instance cannot create a point for an earlier
one. A separate step keeps all lifts of the old points fixed.

Fix a number field \(E\), a finite set \(S\) of its finite
places and \(m\ge2\). Put \(K=EL\) and let \(\mathcal O_{K,S}\)
allow denominators only above \(S\). Use
\(f_d(Z)=Z^3-dZ^2-(d+3)Z-1\).
In the first construction \(T\) starts at \(X_1\) and
is replaced by \(T^5+aX_i^5\) for \(2\le i\le m-1\).
In the second, for totally real \(E\), use a positive
quadratic form in \(m-1\) variables. This is available
for \(m\le5\) and for all \(m\) if \(S\) is empty.
The choice of the prime \(a\) is computable from the data.

\begin{restated}{th:field118}

There is a computable totally real Galois extension
\(L/\Q\) with Galois group a countably infinite product
of cyclic groups of order three. Uniformly for every number
field \(E\), the field \(K=EL\) has effective Northcott and
decidable membership. For any finite \(S\) as above,
membership in \(\mathcal O_{K,S}\) is decidable.

For every \(E,S,m,j,e\) and either available projection
one can compute a prime \(a\) for which the single equation
\begin{equation*}
                     f_{T(X)^3+a}(Z)=0
\end{equation*}
has the following properties simultaneously in all rings
\(\mathcal O_K\subseteq R\subseteq\mathcal O_{K,S}\).
\begin{enumerate}
\item The points over \(R\) are a disjoint union of nonempty
finite sets, one per distinct output of \(W_j(e)\).
Given an output one can effectively list its full set
over \(\mathcal O_{K,S}\) and over every such \(R\)
with a membership test.
\item Each output supplies an integral point over a cyclic
cubic extension of \(E\) in \(K\). These extensions are
jointly linearly disjoint over \(E\). Every infinite subset
of the selected points is Zariski dense.
\item The hypersurface is smooth and geometrically integral.
Its degree is \(2+3\cdot5^{m-2}\) in the first construction
and eight in the quadratic construction.
\end{enumerate}
In particular the binary family has degree five. Over
every totally real finite extension of \(L\) and with any
finite set of allowed denominator primes, the ternary
and quaternary families can both have degree eight.
The coefficients of the quadratic projection may depend
on \(E,S\).
\end{restated}

\begin{figure}[ht]
\centering
\(\begin{tikzcd}[column sep=large]
 \mathcal O_K^m\arrow[r,hook] \arrow[dr,"{(T,Z)}"']&
 R^m\arrow[r,hook]\arrow[d,"{(T,Z)}"]&
 \mathcal O_{K,S}^m\arrow[dl,"{(T,Z)}"]\\
 &\mathcal O_{K,S}^2&
\end{tikzcd}\)
\caption{For each input, a selected point already lies in the
smallest ring. Finiteness is checked in the largest ring.}
\end{figure}
\section{Triples of conjugates and heights}

We first isolate the finiteness input. It guarantees that
a search by rejection terminates. No bound on the number
of rejections will be needed.

\begin{lemma}\label{lem:triples117f}
Let \(C\) be a smooth projective geometrically integral
curve of genus at least four over a number field \(B\),
and fix an affine open with affine coordinates. Only
finitely many integral points of degree three over \(B\)
have a sum \(D\) of their three conjugates with
\(h^0(C_{\overline B},\mathcal O(D))=1\).
\end{lemma}
\begin{proof}
Pass to a fixed finite extension if needed to translate
\(\operatorname{Pic}^3 C\) to the Jacobian \(J\), keeping
the same triples of \(B\)-conjugates. Write
\(\pi:C^{(3)}\to W_3\subset J\) for the Abel map.
On the locus in question the complete linear system
consists of just \(D\), so the fibre is a point.
For a reduced divisor \(P_1+P_2+P_3\), the image of
the differential is spanned by the three evaluations
of regular differentials at the \(P_i\), viewed as
vectors in \(T_0J=H^0(C,\Omega^1)^*\) after choices
of local parameters. This follows by differentiating
the three Abel integrals separately over \(\mathbb C\).
The vectors are independent here by Riemann--Roch.

By Faltings' Mordell--Lang theorem~\cite{Faltings101}
the closure of the images of our triples is a finite
union of translates of abelian subvarieties. Work with
an irreducible component \(A+c\) of positive dimension
\(r\). It is covered densely by the indicated images.
Above its general point the fibre is a single reduced
triple with \(h^0=1\), since the complementary conditions
are closed under the proper Abel map. There is consequently
a unique dominating component of its inverse image and
a rational inverse there, by generic degree one in
characteristic zero.

Suppose \(r\ge2\). Since \(r\le3<\dim J\), the annihilator
\(V\) of \(T_0A\) in \(H^0(C,\Omega^1)\) is nonzero.
The case
\(r=3\) is impossible: then \(W_3=A+c\), whereas differences
of elements of \(W_3\) contain \(C-C\), which generates
\(J\). Thus \(r=2\) and \(\dim V\ge2\).
The differential of the rational inverse at general points
shows that \(T_0A\) lies in the span of the three evaluations.
Their restrictions to \(V\) therefore span at most a line.
The linear system \(V\), after removal of its fixed divisor,
defines a nonconstant map from \(C\) to a projective space.
Except for the finitely many base points, the three points
must all have the same image. Such triples form a family
of dimension at most one because the map has finite fibres.
Allowing some members of the triple to be fixed base points
does not increase this bound. This contradicts \(r=2\).

For \(r=1\) use the rational inverse to pull symmetric
polynomials in the affine coordinates back to the elliptic
translate. Some such polynomial with rational coefficients
is nonconstant there. Indeed the coefficients of the product
of the three linear polynomials
\(V_0+\sum_{\nu}V_\nu x_\nu(P_i)\) in independent variables
\(V_\nu\) determine the unordered triple by factorisation.
At the indicated triples these coefficients are integral.
Pass to a number field defining the translate and the
rational inverse. A nonconstant coefficient is a rational
function on a smooth projective curve of genus one and has
a pole. Siegel's theorem~\cite[\S1]{ABP} gives only finitely
many points with integral value outside its poles. For
clarity, the function defines a finite morphism to the
projective line. The coordinate ring above the affine
line is finite over the polynomial ring in this function,
so integral values give integral affine coordinates after
inverting a fixed finite set of primes. This justifies
the application of Siegel's theorem. The finitely many
points excluded from the rational inverse add only finitely
many triples with \(h^0=1\). This excludes all positive
dimensional components and proves the lemma.
\end{proof}

\subsection{Excluding new elements of small height}

Let \(F/D\) be a finite Galois extension of number fields
with group \(S_3\) or \(C_3\). Suppose the rational prime
\(q_n\) is unramified in \(D\) and at every place above it
the relative inertia group is generated by a transposition
in the first case and is the full group in the second.
For \(\alpha\in F\setminus D\) put \(d=[D(\alpha):D]\).
We claim
\begin{equation}\label{eq:height116}
                 q_n\le 2^{d(d-1)} H(\alpha)^{2d(d-1)},
                      \qquad 2\le d\le6 ,
\end{equation}
where \(H\) is absolute multiplicative height.
At each such place the conjugates of inertia generate
the full group. Inertia cannot act trivially on all
embeddings of the nontrivial intermediate field
\(D(\alpha)\) over \(D\), as the kernel of this action
is normal. Thus every such place
divides the relative discriminant, whose absolute norm is
at least \(q_n^{[D:\Q]}\).

For completeness put \(T=D(\alpha)\) and let \(\mathfrak b\)
be the denominator ideal of \(\alpha\) there. The lattice
generated over \(\mathcal O_D\) by \(1,\alpha,\ldots,\alpha^{d-1}\)
lies in \(\mathfrak b^{-(d-1)}\). Comparing local determinants
bounds the norm of the relative discriminant of \(T/D\)
by the absolute norm of the discriminant of this power basis
times \((\mathrm N\mathfrak b)^{2(d-1)}\).
For conjugates \(x,y\) at any embedding use
\(|x-y|\le2\max(1,|x|)\max(1,|y|)\) in the Vandermonde product.
The resulting archimedean factors and the denominator norm
give the right side of \eqref{eq:height116} raised to
\([D:\Q]\). This proves the bound.

In a fixed number field the height search is effective.
An element of degree \(k\) with height at most \(B\)
has primitive minimal polynomial with coefficients bounded
by \(2^k B^k\), by expanding the product of linear factors
and using the definition of height. Enumerate up to the
degree of the field, test membership by number field
arithmetic and compare heights as real algebraic numbers.
An upper bound for the height of a proposed element can
likewise be computed from its minimal polynomial.
\section[Integral points in a Galois tower]{Integral points over finite extensions of a totally real abelian tower}
\label{sec:field118}

Taking normal closures of nonnormal cubic steps could add
points of relative degree two or six at a single step.
The finiteness assertion for triples does not address those
points. We instead make each step cyclic of degree three.
We also allow denominators over any prescribed finite set
of places. One equation will work for all intermediate
rings between the integers and this localisation.

\subsection{The cubic and the allowed projections}

Use Shanks' polynomial\footnote{D. Shanks, \emph{The simplest
cubic fields}, Math. Comp. \textbf{28} (1974), 1137--1152,
\href{https://doi.org/10.1090/S0025-5718-1974-0352049-8}{doi:10.1090/S0025-5718-1974-0352049-8}.
We verify the needed properties directly.}
\[
 f_d(Z)=Z^3-dZ^2-(d+3)Z-1,\qquad
 D(d)=d^2+3d+9,\qquad \operatorname{disc}(f_d)=D(d)^2.
\]
Let \(\zeta\) be a primitive cube root of unity and put
\(\lambda=3\zeta,\ \lambda'=3\zeta^2\). Then
\begin{equation}\label{eq:shift118f}
  D(d)=(d-\lambda)(d-\lambda'),\qquad
  f_{\lambda}(Z)=(Z-\zeta)^3,\qquad f_d(\zeta)=d-\lambda.
\end{equation}
The last two identities also hold with the conjugate choices.
For a prime \(a>13\) write \(C_a\) in this section for the curve
\[
                         f_{T^3+a}(Z)=0 .
\]

\begin{lemma}\label{lem:triple118f}
Let \(B\) be a number field and \(S\) a finite set of finite
places. On \(C_a\) one can effectively list the \(S\)-integral
points over \(B\). Only finitely many cubic extensions of \(B\)
add an \(S\)-integral point with \(T\notin B\).
On \(X^5+aY^5=h\), for fixed \(h\in B^\times\), the analogous
statements hold with no restriction on the new point.
In an extension, \(S\) denotes all places above the original set.
\end{lemma}
\begin{proof}
The values \(f_d(0)=-1,\ f_d(-1)=1\) make \(Z,Z+1\)
units outside \(S\) at every such point. Their difference
is one, so the effective unit equation~\cite[Theorem~1]{GY36}
gives a finite list for \(Z\) independent of \(a\). Each entry
leaves at most three possible \(T\)'s, by
\[
 T^3=\frac{Z^3-3Z-1}{Z(Z+1)}-a .
\]
For the quintic split the binary form over a finite
extension. Invert primes above \(S\), those needed for the
coefficients of the factors and where \(h\) fails to be a
unit. All five factors take unit values. A linear relation
among three distinct factors has nonzero coefficients. Invert
their supports and divide by one term to get a two-variable
unit equation. The ratios determine the direction and the
fifth power determines the scale up to finitely many choices.
Filter the list in the original field.

The rational function on the right has three simple zeros
because \(D(a)\ne0\), and three simple poles at \(0,-1,\infty\).
Thus the closure of \(C_a\) in \(\mathbb P^1\times\mathbb P^1\)
is smooth and geometrically integral of bidegree \((3,3)\).
Indeed a simple zero rules out a cube, and at a zero or pole
the function or its inverse is a local parameter.
By adjunction the genus is four and the canonical
embedding is the Segre embedding. For a reduced triple
\(D'\) with \(h^0(D')\ge2\), Riemann--Roch gives
\(h^0(K_{C_a}-D')\ge2\). Two independent planes contain
the triple. Their line of intersection lies in the quadric
since it meets it three times. Each line is a fibre of
one ruling, so either \(T\) or \(Z\) is constant. For a conjugate triple with \(T\notin B\)
this puts \(Z\) in the finite list over \(B\).
For the smooth plane quintic the genus is six and the
canonical system consists of conics. A reduced triple
imposes three independent conditions on conics by taking
pairs of lines through two points avoiding the third.
Riemann--Roch therefore gives \(h^0=1\).
Lemma~\ref{lem:triples117f} applies to the remaining triples
with \(S\)-integrality as well. The only use of integrality
in its proof is Siegel's theorem for a nonconstant symmetric
coefficient on an elliptic translate, where one may enlarge
the finite set of places by those above \(S\). Finally a new
point of a cubic extension generates that extension.
\end{proof}

Let \(E\) be a number field, \(S\) a finite set of its finite
places and \(m\ge2\). Write \(X=(X_1,\ldots,X_{m-1})\).
The first projection is available for every \(E,S,m\).
It is \(T=U_{m-1}\), where
\[
          U_1=X_1,\qquad U_j=U_{j-1}^5+aX_j^5\quad(j\ge2).
\]
For totally real \(E\) we also use a quadratic projection.
If \(S=\varnothing\), take \(T=\sum X_j^2\)
in every arity. For \(S\ne\varnothing\) and \(2\le m\le5\)
take the first \(m-1\) terms of
\begin{equation}\label{eq:quad118f}
     Q(X)=X_1^2+\eta X_2^2+\beta X_3^2+\eta\beta X_4^2.
\end{equation}
Here \(\eta,\beta\in\mathcal O_E\) are totally positive,
each \(v\in S\) has \(v(\beta)=1\), and
\(E_v(\sqrt{-\eta})/E_v\) is unramified quadratic, with
\(\eta\) a unit. We normalise \(v\) by assigning value one
to a uniformiser of \(E_v\), and keep this normalisation in
extensions. These choices are effective. At an odd place
prescribe a nonsquare unit for \(-\eta\). At a dyadic place
choose \(b\) whose residue has absolute trace one.
Then \(X^2-X-b\) has separable irreducible reduction, so
take \(-\eta\) in the square class of \(1+4b\) by prescribing
it modulo \(8\mathcal O_{E_v}\). The Chinese remainder theorem
and addition of sufficiently large positive rational integers
in the common modulus give the required signs.

\begin{lemma}\label{lem:height118f}
Let \(B/E\) be a totally real Galois extension of finite
degree a power of three and let \(t\in B\). In every further
totally real extension \(B'/B\) for which \(B'/E\) is Galois
of degree a power of three, an \(S\)-integral solution of
\(Q(X)=t\) has all coordinate heights bounded effectively
in terms of \(E,S,Q,t\) alone. This includes the sum of
squares with \(S=\varnothing\).
\end{lemma}
\begin{proof}
All archimedean absolute values are bounded by taking
each positive summand separately at every real embedding.
If \(t=0\) all coordinates vanish. Otherwise take any
place over \(v\in S\). Its local degree over \(E_v\) is
odd, so adjoining \(\sqrt{-\eta}\) still gives an
unramified quadratic extension. With missing coordinates
set to zero, write \(z=X_1+\sqrt{-\eta}X_2\) and
\(w=X_3+\sqrt{-\eta}X_4\). The two terms
\(\mathrm N(z)\) and \(\beta\mathrm N(w)\) have distinct
valuations whenever both are nonzero. Indeed, after
normalising at the upper place, their valuations are
respectively even and odd. Consequently
\[
                 2v(z)\ge v(t),\qquad 1+2v(w)\ge v(t).
\]
Conjugating in the local quadratic extension preserves
these bounds. Adding and subtracting gives
\(v(X_j)\ge (v(t)-1)/2-v(2)\) for every coordinate.
The places over \(S\) in \(B\) give a finite list of such
bounds. A single positive rational integer therefore clears
the denominators in every \(B'\). Together with the
archimedean bounds this gives the asserted bound for
absolute multiplicative height.
\end{proof}

\subsection{A common tower and its integral points}

For \(K/E\) algebraic let \(\mathcal O_{K,S}\) denote
the elements integral at all finite places outside those
over \(S\). 

\begin{theorem}\label{th:field118}
There is a computable totally real Galois extension
\(L/\Q\) with Galois group a countably infinite product
of cyclic groups of order three. Uniformly for every number
field \(E\), the field \(K=EL\) has effective Northcott and
decidable membership. For any finite \(S\) as above,
membership in \(\mathcal O_{K,S}\) is decidable.

For every \(E,S,m,j,e\) and either available projection
one can compute a prime \(a\) for which the single equation
\begin{equation}\label{eq:family118f}
                     f_{T(X)^3+a}(Z)=0
\end{equation}
has the following properties simultaneously in all rings
\(\mathcal O_K\subseteq R\subseteq\mathcal O_{K,S}\).
\begin{enumerate}
\item The points over \(R\) are a disjoint union of nonempty
finite sets, one per distinct output of \(W_j(e)\).
Given an output one can effectively list its full set
over \(\mathcal O_{K,S}\) and over every such \(R\)
with a membership test.
\item Each output supplies an integral point over a cyclic
cubic extension of \(E\) in \(K\). These extensions are
jointly linearly disjoint over \(E\). Every infinite subset
of the selected points is Zariski dense.
\item The hypersurface is smooth and geometrically integral.
Its degree is \(2+3\cdot5^{m-2}\) in the first construction
and eight in the quadratic construction.
\end{enumerate}
In particular the binary family has degree five. Over
every totally real finite extension of \(L\) and with any
finite set of allowed denominator primes, the ternary
and quaternary families can both have degree eight.
The coefficients of the quadratic projection may depend
on \(E,S\).
\end{theorem}
\begin{proof}
Enumerate the tuples of the theorem as labels \(i\), with
associated data \(E_i,S_i,m_i\) and projection. Fix the
quadratic coefficients, when used, at assignment.
Starting with \(L_0=\Q\), assign label \(n\) at stage \(n\).
At most one output is served at each stage, by a fair queue.
Simulate the first \(n\) labels for \(n\) computation
steps and append previously unseen outputs in label order.
Serve the first item if the queue is nonempty. Throughout,
\(E_i^c\) denotes the normal closure of \(E_i/\Q\).
The finite extensions \(L_s/\Q\) constructed below are Galois
with elementary abelian group of exponent dividing three.

\emph{Choosing \(a_n\).}
Use Lemma~\ref{lem:triple118f} over \(B=E_nL_{n-1}\)
with places above \(S_n\) to list the unit equation
candidates \(Z\). This list is independent of \(a_n\).
For each
\(v=(Z^3-3Z-1)/(Z(Z+1))\), choose a separate large
rational prime splitting completely in \(B^c(\zeta)\),
outside the allowed denominators and earlier moduli.
At one place prescribe a nonzero residue of \(a_n\)
making \(v-a_n\) a noncube. This excludes every initial
point over \(\mathcal O_{B,S_n}\).

Choose also a fresh prime \(p_n>13\), congruent to one
modulo three, unramified in \(E_n^cL_{n-1}\), avoiding
all earlier \(D(a_j)\) and all moduli just used.
Prescribe \(p_n\Vert D(a_n)\) by lifting one simple
root modulo \(p_n\) to a nonroot modulo \(p_n^2\).
Require \(D(a_n)\) to be a unit at all earlier \(p_j\),
at all earlier primes \(r_s\) defined below, and at all
earlier auxiliary primes \(q\) used to protect labels.
At each of these primes at most two residues are
forbidden by \(D\), and residue zero may also be
avoided. All moduli can be taken coprime across these
requirements. The Chinese remainder theorem and
Dirichlet's theorem now give arbitrarily large distinct
primes \(a_n>13\), chosen also unramified in \(E_n^cL_{n-1}\).

\emph{Separating the labels.}
Suppose the request served at stage \(n\) has label \(i\).
Put \(H=5^{m_i-2}\) in the first construction and \(H=2\)
in the quadratic one. For every \(l\ne i\) with \(l\le n\)
choose a distinct rational prime \(q_l\) splitting completely
in
\begin{equation}\label{eq:split118f}
        E_l^c L_{n-1}\,\operatorname{Spl}
            \big(D(X^{3H}+a_i)\big)\,\Q(\zeta)
\end{equation}
such that both \(\lambda-a_l,\lambda'-a_l\) are
noncubes modulo \(q_l\). These primes are chosen above
\(13\), larger than every \(D(a_j)\) for \(j\le n\),
outside all current denominator supports and all previous
auxiliary primes, and prime to \(3H\).
We write \(\operatorname{Spl}\) for a splitting field
over \(\Q\).

To justify the simultaneous noncube conditions start
with the field \(D_0\) in \eqref{eq:split118f} with
\(L_{l-1}\) in place of \(L_{n-1}\).
It is unramified at \(p_l\). In fact the displayed
polynomial is separable modulo every prime outside
\(3H D(a_i)\), and \(p_l\nmid D(a_i)\) by the choices
in both possible orders of assignment.
The two places of \(\Q(\zeta)\) over \(p_l\) give the
valuation vectors \((1,0)\) and \((0,1)\) on
\(\lambda-a_l,\lambda'-a_l\). They remain so over \(D_0\).
Thus adjoining the two cube roots gives a Kummer
extension of degree nine over \(D_0\).

Adjoin next the accepted cyclic cubics from stages
\(l\le s<n\) in order. Each was totally ramified at
its own \(r_s\), which was unramified in \(E_l^cL_{s-1}\).
These primes exceed \(13\) and divide neither \(D(a_l)\)
nor \(D(a_i)\), even if \(i>s\), by the avoidance condition
at assignment. Hence the compositum already formed,
including both Kummer radicals and the displayed
splitting field, is unramified at \(r_s\).
Adjoining the next cubic multiplies the degree by three
both with and without the two radicals. The Kummer degree
over \eqref{eq:split118f} remains nine.
Chebotarev~\cite{Cheb51} in the full compositum now gives
the required primes by taking an automorphism trivial
on \eqref{eq:split118f} and nontrivial on each cube root.
The compositum is normal and conjugation can exchange
the two conditions but preserves their conjunction.
The primes can be found by search.

\emph{Choosing integral coordinates.}
At the \(b\)-th distinct output of label \(i\) avoid
the first \(b\) nonzero integer polynomials on \(X\)
in a fixed enumeration. At every current \(q_l\)
require \(q_l\Vert D(T^3+a_i)\), and at all the earlier
protection primes require \(D(T^3+a_i)\) to be a unit.

In the first construction set \(X_1=w\) and take all
other coordinates to be rational integers divisible by
the squares of the current and earlier protection primes.
Choose them so that none of the polynomials to be avoided
becomes identically zero in \(w\), using the Zariski
density of the grid. At the current primes the congruence
on \(w\) is now a simple root of \(D(w^{3H}+a_i)\)
lifted to a nonroot modulo the square. At the old primes
take \(w\) divisible by the prime, using the fact that
\(D(a_i)\) is a unit there.

In the quadratic construction choose a direction
\(u\in E_i^{m_i-1}\) with \(Q(u)=1\) and take \(X=wu\).
In one variable take \(u=1\). Otherwise write
\(Q=X_1^2+Q_0(X_2,\ldots,X_{m_i-1})\) and use
\[
        u=\left(\frac{1-Q_0(v)}{1+Q_0(v)},
                 \frac{2v}{1+Q_0(v)}\right).
\]
Choose \(v\) on the rational integer grid divisible by
all current and earlier protection primes. Thus the
denominator is a unit above those primes. The formula
parametrises a dense open of \(Q=1\), with inverse
\(v=(u_2,\ldots,u_{m_i-1})/(1+u_1)\).
The lines through these directions have dense union
since every vector of nonzero norm over an algebraic
closure is a scalar multiple of a unit vector.
Choose \(v\) so that none of the finitely many
polynomials vanishes identically along the resulting
line. Require \(w\) to be divisible by a positive
rational integer clearing the denominators of \(u\)
and coprime to all the protection primes. This can be
the absolute norm of \(1+Q_0(v)\). Since \(T=w^2\),
use the same congruences on \(w\) as before. In
particular the specialised cubic always has rational
integer coefficients even when \(Q\) does not.

In either case \(P(w)=D(T(w)^3+a_i)\) is squarefree.
Indeed every finite critical value of \(T(w)^3+a_i\)
is an integer by the composition of translated powers,
whereas \(\lambda,\lambda'\) are nonreal. By complete splitting in the splitting field and
exclusion of the leading coefficient and discriminant primes,
choose a prime divisor
\(r_n\) of a value of \(P\) with a simple root modulo
\(r_n\), outside all previous congruences, all primes
dividing \(\prod_{j\le n}D(a_j)\), and all primes
ramifying in \(L_{n-1}\prod_{j\le n}E_j^c\).
Writing \(B_*\ge1\) for an upper bound on all previously
retained height bounds, require
\[
              r_n>\max(2^{120n},2^6B_*^{12}).
\]
Lift to \(r_n\Vert P(w)\). The Chinese remainder theorem
allows arbitrarily large positive integers \(w\) meeting
every condition and avoiding the prescribed finite list
of zeros.

Put \(d=T(w)^3+a_i\). At any of \(r_n\) and the current
\(q_l\) the polynomial \(D\) has two distinct roots in the
residue field. Thus the local field contains \(\zeta\)
and, after choosing the conjugate if needed,
\(d-\lambda\) has valuation one. By \eqref{eq:shift118f},
\(f_d(Z+\zeta)\) is Eisenstein. The field \(A\) generated
over \(\Q\) by a root of \(f_d\) is therefore cubic,
totally ramified at these primes and cyclic since
the discriminant is a nonzero square. It is totally real
and disjoint from \(L_{n-1}\prod_{j\le n}E_j^c\)
by ramification at \(r_n\).

\emph{Acceptance and preservation of the lifts.}
For each \(l\le n\) put \(B_l=E_lL_{n-1}\).
Reject \(A\) if some \(C_{a_l}\) gains an
\(S_l\)-integral point over \(B_lA\) with \(T\notin B_l\),
or if any retained quintic for that label gains an
\(S_l\)-integral point. The lists of retained quintics
and height bounds are initially empty. Every test
is effective by Lemma~\ref{lem:triple118f}. After
rejection keep the other choices fixed and repeat with
a larger \(r_n\), unramified also in all rejected
cubics of this stage. For each \(l\) the extensions
\(B_lA/B_l\) tried are distinct by total ramification
above the new prime. Lemma~\ref{lem:triple118f} therefore
allows only finitely many rejections. Write \(A_n=A\)
for the accepted cubic and put \(L_n=L_{n-1}A_n\).
An idle stage has \(L_n=L_{n-1}\).

If \(l\ne i\) a new projected point would have
\(T\in B_l\) and \(Z\) generating \(B_lA_n\) over \(B_l\).
At \(q_l\) the latter extension is totally ramified,
the base splits completely over \(\Q\), and \(T\) is
integral. Hence \(D(T^3+a_l)\) must vanish modulo
the place, since a unit discriminant permits only
unramified roots. Both possible congruences
\(T^3=\lambda-a_l\) and \(T^3=\lambda'-a_l\) were
excluded. Thus only the served label can gain points,
and it gains the prescribed point with integral \(X,Z\).

For each newly computed projected point over \(B_iA_n\),
compute all lifts there. For the first projection use
the quintics in Lemma~\ref{lem:triple118f} recursively,
retaining every nonzero right hand side encountered
even if there is no lift. At zero the only solution is
the zero pair throughout the union. Indeed \(X^5+a_i\)
is Eisenstein over \(E_i\) at places above \(a_i\);
all subsequent finite composita \(E_iL_s/E_i\) have
degree a power of three. For the quadratic projection
retain the bound of Lemma~\ref{lem:height118f} and
enumerate the finite list of bounded-height elements
in \(B_iA_n\). This lemma applies because every
\(E_iL_s/E_i\) is Galois of degree a power of three.

For a later accepted stage \(s\), each
\(x\in E_iL_s\setminus E_iL_{s-1}\) satisfies
\begin{equation}\label{eq:height118f}
                     r_s\le 2^6 H(x)^{12},
\end{equation}
where \(H(x)\) is multiplicative absolute height.
Indeed \(x\) generates the cubic extension over
\(E_iL_{s-1}\), totally ramified at every prime over
\(r_s\). Apply the power-basis discriminant estimate
in \eqref{eq:height116} with relative degree three.
This rules out new lifts within a retained height
bound. Thus both types of lifts of all earlier points
are preserved. For an arbitrary fixed \(E\) the same
argument gives \eqref{eq:height118f} after an effective
index, since \(r_s>2^{120s}\) eventually exceeds the
absolute discriminant of \(E\). Consequently a given
height bound reduces enumeration in \(EL\) to a finite
number field. This proves effective Northcott and the
two membership claims by the procedure following
\eqref{eq:height116} and finite place tests.

The fair queue serves infinitely many requests, so
the disjoint cubics give the asserted infinite product.
Every point over \(\mathcal O_{K,S}\) appears at a
finite stage. The finite sets of new lifts occur
precisely on the served outputs, and each includes
the prescribed integral point. Intersecting each
set with \(R^m\) therefore preserves nonemptiness.
These prescribed points lie in independent cubic
fields over \(E\), by the choice of \(r_n\).

Finally both projections \(T\) have no nonzero critical
value. At \(T=0\) the cubic is separable. Elsewhere
the smoothness of \(C_a\) therefore gives smoothness
of the hypersurface. Over an algebraic closure take
any simple irreducible factor of \(T^3+a-\lambda\),
which exists by specialising all coordinates except
\(X_1\) to zero. The translated cubic is Eisenstein
at this factor by \eqref{eq:shift118f}, proving geometric
integrality. The prescribed projections avoid every
fixed nonzero integer polynomial eventually. This also
gives density over \(\overline{\Q}\), by taking the
product of all conjugates of any proposed relation.
The projection is finite by monicity, so every infinite
subset of the prescribed points is dense on the
hypersurface. The degrees follow from the formulas.
\end{proof}

\begin{corollary}\label{cor:rank118f}
Fix label \(i\) and write \(B_0=E_iL_{i-1}\), the field at its
assignment. Inside \(K=E_iL\) take the compositum over \(B_0\)
of the cyclic cubic extensions of \(B_0\) supporting an
\(R\)-point. Its Galois group is a product of exactly
\(\# W_{j_i}(e_i)\) copies of the cyclic group of order three,
including the empty and countably infinite products.
\end{corollary}
\begin{proof}
Write \(F/B_0\) for one such cubic. At the first stage \(s\)
with \(F\subset E_iL_s\) one has
\(F\cap E_iL_{s-1}=B_0\). A projected point defined over
\(F\) cannot be defined over \(B_0\) by the initial
exclusion. The acceptance test thus puts \(T\) in \(B_0\)
and \(Z\) generates \(F\) over \(B_0\).

If \(u\ge i\) is any stage serving a different label, its
protection prime for \(i\) splits completely in \(B_0\).
At that prime \(D(T^3+a_i)\) is a unit by the noncube
conditions. Hence \(F/B_0\) is unramified there.
In the product of cubic Galois groups over \(B_0\) this
inertia group is precisely the factor for stage \(u\).
Indeed all preceding fields split there, the cubic of
stage \(u\) is totally ramified, and all later cubics
have unit discriminant there by the old-prime congruences.
Thus \(F\) is contained in the compositum of the factors
serving \(i\). Conversely each such factor supplies
a point. Independence gives the claim.
\end{proof}

The corollary counts independent factors. A product of
cyclic groups admits diagonal quotients, so this argument
does not count all individual cubic point fields as in
the nonnormal tower of \cite[Section 618]{Comp118}. For the decision problem even
a program printing at most one symbol suffices. Its
point set is finite in every indicated ring and is
nonempty exactly when the symbol appears. This proves
undecidability under the finite-set promise. Over each
computable intermediate ring, infinitude is \(\Pi^0_2\)-complete
and finiteness is \(\Sigma^0_2\)-complete. Indeed distinct
solutions can be enumerated. For the converse, given a
computable relation \(R(e,i,t)\), report \(k\) once every
\(i\le k\) has a witness \(t\). Infinitely many reports
are equivalent to \(\forall i\,\exists t\,R(e,i,t)\).

\begin{example}
For \(a_i=17,\ a_l=19\) one has \(D(17)=349\) and
\(D(19)=7\cdot61\), giving the distinct simple primes
\(349,61\) for the two cubic-class tests. With \(H=2\),
\(w=97\), the value \(d=w^6+17=832972004946\) gives
\(2791\Vert D(d)\) and \(6397\Vert D(d)\).
At \(2791\) the two critical residues are \(273,2515\).
Subtracting \(17\) gives two sixth powers, whereas
subtracting \(19\) gives \(254,2496\) whose \(930\)-th
powers are \(91,2699\). Thus neither is a cube.
A second choice \(w=329\) gives the corresponding primes
\(3739,193\), with the first cubic split at \(3739\)
and the second unramified at \(2791\). These numbers
check the local conditions only. They do not test the
height thresholds or certify acceptance by the integral
point comparisons.
\end{example}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}